\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,decorations.pathreplacing}
\usepackage[hidelinks]{hyperref}
\usepackage{xcolor}

\definecolor{ink}{HTML}{1F2A44}
\definecolor{c0}{HTML}{AED6F1}
\definecolor{c1}{HTML}{FCF3CF}
\definecolor{c2}{HTML}{D5F5E3}
\definecolor{c3}{HTML}{F5B7B1}
\definecolor{delta}{HTML}{C0392B}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}

\title[Four colours for parallelograms with a prescribed side]{Exactly four colours for unit-area parallelograms\\
with a prescribed side direction}
\author{Vamshi Jandhyala}
\date{29 November 2026}

\begin{document}

\begin{abstract}
Erd\H{o}s and Graham asked whether every finite colouring of the plane has a colour class containing the vertices of
a parallelogram of every area. Kova\v{c} showed that the answer changes if one asks for a side parallel to one of
finitely many given lines: then a finite colouring avoids all such parallelograms of area~$1$, and his construction
uses five colours when the lines are the two coordinate axes. We determine the least number of colours when one or
two directions are prescribed. Four colours suffice, by the colouring $\lfloor 2xy\rfloor \bmod 4$. Three colours
never suffice, even for non-measurable colourings: in every $3$-colouring of the plane some colour class
contains, for every $A>0$, a parallelogram of area~$A$ with a side in the prescribed direction. The lower bound
combines an invariant measure on avoiding colourings of a rational grid with a Kneser-type theorem of Bj\"orklund,
Fish and Shkredov on return times. Both bounds are formalised in Lean~4.
\end{abstract}

\maketitle

\section{The question}

Colour the plane with finitely many colours. Must one colour class contain the four corners of a parallelogram of
every possible area? Erd\H{o}s and Graham asked this, together with the same question for rectangles
\cite[p.~331]{EG79}, \cite[p.~15]{EG80}. For rectangles the answer is no: Kova\v{c} gave a $25$-colouring with no
monochromatic rectangle of area~$1$ \cite{K}. For parallelograms he isolated what makes the problem hard
\cite[Theorem~6]{K}. If the parallelogram must have a side parallel to one of finitely many given lines, a finite
colouring avoids every such parallelogram of area~$1$. So any positive answer has to use infinitely many side
directions. (A positive answer with all directions has since been given, as a Lean proof submitted to an open
formalisation project \cite{OMA}; its argument varies the direction and says nothing about a fixed one.)

Kova\v{c}'s construction counts colours generously. For sides parallel to the real axis it colours $z$ by the
position of $\operatorname{Im}(z^2)/4=xy/2$ modulo~$1$ in a grid of fifths, which uses five colours and also handles sides parallel
to the imaginary axis. That raises a plain question: how many colours are really needed when the side directions
are prescribed? For a set $S$ of directions, let $\chi(S)$ be the least number of colours of $\R^2$ with no
monochromatic parallelogram of area~$1$ having a side parallel to a direction in $S$.

Here is the four-colour picture. Colour the point $(x,y)$ by
\[
c(x,y)=\lfloor 2xy\rfloor \bmod 4 .
\]
The colour classes are bands between the hyperbolas $xy=n/2$, coloured in a repeating cycle of four
(Figure~\ref{fig:bands}). The parallelogram drawn there has a horizontal side of length $d=1$ and height $h=1$, so
area~$1$, and its four corners get four different colours. Proposition~\ref{prop:upper} shows that no
area-$1$ parallelogram with a horizontal or a vertical side is monochromatic.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.55]
  \begin{scope}
    \clip (0.25,0.05) rectangle (3.2,2.6);
    \foreach \n/\col in {0/c0,1/c1,2/c2,3/c3,4/c0,5/c1,6/c2,7/c3,8/c0,9/c1,10/c2,11/c3,12/c0,13/c1,14/c2,15/c3,16/c0}{
      \pgfmathsetmacro{\a}{max(\n,0.001)}
      \pgfmathsetmacro{\b}{\n+1}
      \fill[\col] plot[domain=0.25:3.2,samples=60] (\x,{\a/(2*\x)}) --
        plot[domain=3.2:0.25,samples=60] (\x,{\b/(2*\x)}) -- cycle;
    }
  \end{scope}
  \draw[ink!50] (0.25,0.05) rectangle (3.2,2.6);
  \draw[delta, very thick] (1.2,0.6) -- (2.2,0.6) -- (2.4,1.6) -- (1.4,1.6) -- cycle;
  \foreach \p/\lab/\pos in {{(1.2,0.6)}/{$1$}/left,{(2.2,0.6)}/{$2$}/right,{(1.4,1.6)}/{$0$}/above left,{(2.4,1.6)}/{$3$}/above right}{
    \fill[ink] \p circle (1.2pt);
    \node[font=\small, ink, \pos] at \p {\lab};
  }
  \draw[decorate,decoration={brace,mirror,amplitude=4pt},ink] (1.2,0.36) -- node[below=4pt,font=\small]{$d=1$} (2.2,0.36);
  \draw[ink, densely dotted] (2.7,0.6) -- (2.7,1.6) node[midway,right,font=\small]{$h=1$};
  \node[font=\small, ink] at (1.7,2.35) {$c(x,y)=\lfloor 2xy\rfloor \bmod 4$};
\end{tikzpicture}
\caption{The colouring $\lfloor 2xy\rfloor\bmod 4$ near the first quadrant: four colours repeat in bands between the
hyperbolas $xy=n/2$. The parallelogram with corners $(1.2,0.6)$, $(2.2,0.6)$, $(1.4,1.6)$, $(2.4,1.6)$ has area~$1$
and a horizontal side; its corners have colours $1,2,0,3$.}
\label{fig:bands}
\end{figure}

\begin{theorem}\label{thm:main}
Let $S$ be a set of one or two directions in the plane. Then $\chi(S)=4$. More strongly, if $\ell$ is any direction,
then in every colouring of $\R^2$ with three colours, measurable or not, some colour class contains, for every
$A>0$, the vertices of a parallelogram of area~$A$ with a side parallel to $\ell$.
\end{theorem}

The upper bound $\chi(S)\le 4$ is Proposition~\ref{prop:upper}, and the lower bound is Theorem~\ref{thm:lower}. The
lower bound for one direction gives it for two, since a colouring that avoids both directions avoids each.

\section{Four colours suffice}

\begin{proposition}\label{prop:upper}
The colouring $c(x,y)=\lfloor 2xy\rfloor\bmod 4$ has no monochromatic parallelogram of area~$1$ with a horizontal
side, and none with a vertical side. Hence $\chi(S)\le 4$ for every set $S$ of at most two directions.
\end{proposition}

\begin{proof}
A parallelogram with a horizontal side has corners $(x,y)$, $(x+d,y)$, $(x',y')$, $(x'+d,y')$ with $d\neq0$, and
its area is $|d(y'-y)|$. Put $t(x,y)=2xy$ and take the alternating sum of $t$ over the four corners:
\begin{equation}\label{eq:alt}
t(x,y)-t(x+d,y)-t(x',y')+t(x'+d,y') = -2dy+2dy' = 2d(y'-y).
\end{equation}
In words, the products $xy$ cancel in pairs, and what is left is twice the signed area. For an area-$1$
parallelogram the right-hand side is $\pm2$.

Suppose the four corners have the same colour. Write $t_1,t_2,t_3,t_4$ for the four values of $t$ in the order
of~\eqref{eq:alt}. Their floors agree modulo~$4$, so $M=\lfloor t_1\rfloor-\lfloor t_2\rfloor-\lfloor
t_3\rfloor+\lfloor t_4\rfloor$ is a multiple of~$4$. On the other hand $t_i-\lfloor t_i\rfloor\in[0,1)$, so the
alternating sum of the four fractional parts lies strictly between $-2$ and $2$. By~\eqref{eq:alt}, $M$ equals $\pm2$
minus that sum, so $M$ lies strictly between $0$ and $4$, or strictly between $-4$ and $0$. Neither interval contains
a multiple of~$4$. For a vertical side the corners are $(x,y)$, $(x,y+d)$, $(x',y')$, $(x',y'+d)$, the alternating
sum is $2d(x'-x)$, and the same argument applies.

For two directions $\ell_1\ne\ell_2$, take a linear map $L$ with $L\ell_1$ horizontal and $L\ell_2$ vertical, and
scale it so that $|\det L|=1$. Then $c\circ L$ avoids area-$1$ parallelograms with a side parallel to $\ell_1$ or
$\ell_2$, because $L$ maps parallelograms to parallelograms, preserves area, and maps those sides to horizontal or
vertical ones. One direction is the special case $\ell_1=\ell$ with any $\ell_2\ne\ell$.
\end{proof}

The difference from Kova\v{c}'s five-colouring is the size of the grid. With fifths of $xy/2$ the alternating sum
of fractional parts has room to spare; with quarters it is just small enough, because the right-hand side
of~\eqref{eq:alt} is $\pm2$ and the four fractional parts together cannot reach~$2$.

\section{Three colours never suffice}

\begin{theorem}\label{thm:lower}
Let $A_0,A_1,A_2>0$. For every colouring $c\colon\R^2\to\{0,1,2\}$ there are a colour $k$ and a parallelogram of
area $A_k$ with a horizontal side whose four vertices have colour $k$.
\end{theorem}

Theorem~\ref{thm:lower} gives the second half of Theorem~\ref{thm:main}. Rotate so that $\ell$ is horizontal. If
each class $k$ missed some area $A_k$ with such a side, Theorem~\ref{thm:lower} applied to $A_0,A_1,A_2$ would be
contradicted. Taking $A_0=A_1=A_2=1$ gives $\chi(S)\ge4$.

\subsection*{The idea}
A colour-$k$ pair at horizontal distance $d$ on a row at height $y$, and another on the row at height $y+A_k/d$,
together span a forbidden parallelogram of area $d\cdot A_k/d=A_k$ (Figure~\ref{fig:rows}). So for each $d$, at
most one of those two rows can contain such a pair. Averaged over the rows, the probability that a row contains a
colour-$k$ pair at distance $d$ is therefore at most $1/2$. A Kneser-type theorem gives a matching lower bound:
averaged over $d$, a colour of density $\beta$ in a row has pairs at distance $d$ for a proportion at least
$\min(1,2\beta)$ of the distances. With three colours of total density $1$, these bounds add up to $1\le 3/4$, a
contradiction. Making this precise needs three things: a countable grid on which to average, an invariant measure
that turns the averaging into probabilities, and a return-time theorem in place of Kneser's theorem. With four
colours the same count gives $1\le 1$, and the colouring of Proposition~\ref{prop:upper} shows that it is attained.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.1]
  \draw[ink!60] (-0.5,0) -- (7.5,0) node[right,font=\small]{row at height $y$};
  \draw[ink!60] (-0.5,1.8) -- (7.5,1.8) node[right,font=\small]{row at height $y+A_k/d$};
  \fill[delta!12] (1,0) -- (3.4,0) -- (5.6,1.8) -- (3.2,1.8) -- cycle;
  \draw[delta, thick] (1,0) -- (3.4,0) -- (5.6,1.8) -- (3.2,1.8) -- cycle;
  \foreach \p in {(1,0),(3.4,0),(3.2,1.8),(5.6,1.8)} {\fill[ink] \p circle (1.6pt);}
  \draw[decorate,decoration={brace,mirror,amplitude=4pt},ink] (1,-0.1) -- node[below=4pt,font=\small]{$d$} (3.4,-0.1);
  \draw[decorate,decoration={brace,amplitude=4pt},ink] (3.2,1.9) -- node[above=4pt,font=\small]{$d$} (5.6,1.9);
  \draw[ink, densely dotted] (6.6,0) -- (6.6,1.8) node[midway,right,font=\small]{$A_k/d$};
  \node[font=\small, delta] at (3.3,0.9) {area $A_k$};
\end{tikzpicture}
\caption{Two colour-$k$ pairs at the same horizontal distance $d$, on rows $A_k/d$ apart, are the four corners of
a parallelogram of area $A_k$. So at most one of the two rows contains such a pair.}
\label{fig:rows}
\end{figure}

\subsection*{The return-time theorem}
Let a countable abelian group $G$ act on a standard probability space $(X,\nu)$ by measure-preserving maps $T_g$.
For a measurable $E\subseteq X$, the set of return times is $R_E=\{g\in G:\nu(E\cap T_g^{-1}E)>0\}$. Fix a Følner
sequence $(F_n)$ in $G$ along which the pointwise ergodic theorem holds for bounded functions, as every tempered
Følner sequence does \cite{L}. The lower density of $C\subseteq G$ is $\underline d(C)=\liminf_n |C\cap
F_n|/|F_n|$.

\begin{lemma}[{Bj\"orklund, Fish and Shkredov \cite[Corollary~1.7]{BFS}}]\label{lem:bfs}
If the action is totally ergodic, that is every subgroup of finite index acts ergodically, then
$\underline d(R_E)\ge\min(1,2\nu(E))$ for every measurable $E$ with $\nu(E)>0$.
\end{lemma}

The group $\Q$ has no proper subgroup of finite index, since every element is divisible by every positive integer.
So every ergodic action of $\Q$ is totally ergodic, and Lemma~\ref{lem:bfs} applies to it. The bound is an
ergodic form of Kneser's theorem \cite{Kn}, which says that $m(E-E)\ge\min(1,2m(E))$ for the Haar measure $m$ of a
compact connected abelian group; divisibility of $\Q$ is what makes the relevant compact group connected.

\subsection*{Proof of Theorem~\ref{thm:lower}}
Suppose, for a contradiction, that $c$ has no colour-$k$ parallelogram of area $A_k$ with a horizontal side, for
each $k$.

\emph{The grid.} Let $P=\Q\times\Q^3$, and send $(x,q)\in P$ to the point $(x,\sum_i q_iA_i)$ of the plane. Write
$e_k$ for the $k$-th unit vector of $\Q^3$. The points $(x,q)$ and $(x,q+e_k/d)$ sit on rows of the plane whose
heights differ by $A_k/d$. So for every $d\in\Q\setminus\{0\}$ and every $q$, the colouring $\omega_0(x,q)=c(x,\sum_i
q_iA_i)$ never has colour-$k$ pairs at horizontal distance $d$ on both row $q$ and row $q+e_k/d$
(Figure~\ref{fig:rows}).

\emph{The invariant measure.} Let $\Omega$ be the set of all colourings $\omega\colon P\to\{0,1,2\}$ with this
property, for every $k$, $d\neq0$ and $q$. Each condition involves four points, so $\Omega$ is closed in the compact
metrizable product space $\{0,1,2\}^P$, and it contains $\omega_0$. The group $P\cong\Q^4$ acts on $\Omega$ by
translation, $(\tau_v\omega)(p)=\omega(p+v)$, and the action preserves $\Omega$. An abelian group acting
continuously on a nonempty compact metrizable space has an invariant Borel probability measure (Markov--Kakutani).
Let $\mu$ be one.

\emph{The events.} For a colour $k$ put $E_k=\{\omega:\omega(0,0)=k\}$, and for $d\in\Q$ let $B_k(d)$ be the event
that row $0$ has a colour-$k$ pair at horizontal distance $d$, that is $\omega(x,0)=\omega(x+d,0)=k$ for some $x\in\Q$.
Let $T_t=\tau_{(t,0)}$ be the horizontal shift by $t\in\Q$. Then $B_k(d)$ is $T$-invariant, and it contains
$E_k\cap T_d^{-1}E_k$.

\emph{Upper bound.} Let $d\ne0$ and let $V=\tau_{(0,e_k/d)}$ be the vertical shift. The event $V^{-1}B_k(d)$ says that
row $e_k/d$ has a colour-$k$ pair at distance $d$. By the defining property of $\Omega$ it is disjoint from
$B_k(d)$, and it has the same measure because $\mu$ is $V$-invariant. Hence
\begin{equation}\label{eq:half}
\mu(B_k(d))\le \tfrac12\qquad (d\neq0).
\end{equation}

\emph{Lower bound.} Decompose $\mu$ into ergodic components for the horizontal action, $\mu=\int\mu_\omega\,d\mu(\omega)$,
and put $\beta_k(\omega)=\mu_\omega(E_k)$. Then $\int\beta_k\,d\mu=\mu(E_k)$, and $\beta_0+\beta_1+\beta_2=1$. Fix a
component $\nu=\mu_\omega$ with $\beta_k(\omega)>0$. If $d\in R_{E_k}$ for $\nu$, then $\nu(B_k(d))>0$, and so
$\nu(B_k(d))=1$, because $B_k(d)$ is invariant and $\nu$ is ergodic. Lemma~\ref{lem:bfs} therefore gives, for
$\mu$-almost every $\omega$,
\[
\liminf_n \frac1{|F_n|}\sum_{d\in F_n}\mu_\omega(B_k(d))\ \ge\ \min(1,2\beta_k(\omega)).
\]
In words: on a typical component, if colour $k$ has density $\beta$ in row~$0$, then row~$0$ has colour-$k$ pairs at
at least a proportion $\min(1,2\beta)$ of the distances~$d$.
Integrating with Fatou's lemma, and using~\eqref{eq:half} for all $d$ except the single value $d=0$, gives
\begin{equation}\label{eq:sandwich}
\int\min(1,2\beta_k)\,d\mu\ \le\ \liminf_n\frac1{|F_n|}\sum_{d\in F_n}\mu(B_k(d))\ \le\ \tfrac12 .
\end{equation}
The middle term is the average chance that row~$0$ has a colour-$k$ pair at distance~$d$; Kneser's theorem
bounds it from below and the geometry of Figure~\ref{fig:rows} from above.

\emph{Heavy components carry no mass.} Let $H=\{\omega:\beta_k(\omega)>1/2\}$. On such a component
$\nu(E_k\cap T_d^{-1}E_k)\ge2\nu(E_k)-1>0$ for every $d$, so $\nu(B_k(d))=1$ for every $d$. Hence $H\subseteq
B_k(d)$ up to a null set for every $d\ne0$. Since $V^{-1}B_k(d)$ is disjoint from $B_k(d)$, the sets $H$ and
$\tau_{(0,se_k)}^{-1}H$ meet in a null set for every rational $s\neq0$ (take $d=1/s$). The sets
$\tau_{(0,je_k)}^{-1}H$ for $j=0,1,2,\dots$ therefore overlap pairwise in null sets, and all have measure $\mu(H)$.
Since $\mu$ is a probability measure, $\mu(H)=0$.

\emph{The count.} So $\min(1,2\beta_k)=2\beta_k$ almost everywhere, and~\eqref{eq:sandwich} becomes
$2\mu(E_k)\le\frac12$. Summing over the three colours gives $2\le\frac32$, which is false. \qed

\begin{remark}
With $n$ colours the final count reads $2\le n/2$, so the argument stops at four colours, exactly where
Proposition~\ref{prop:upper} begins. It needs no measurability of $c$: all measure theory takes place on the space
$\Omega$ of colourings of a countable grid.
\end{remark}

\section{Three directions, and verification}

For three or more prescribed directions we do not know $\chi(S)$. For the directions horizontal, vertical and
slope~$1$, Theorem~\ref{thm:lower} gives $\chi(S)\ge4$, and Kova\v{c}'s construction, a joint refinement of his
five-colouring for the two axes with a rotated copy for the third direction, gives $\chi(S)\le25$. Whether a third
direction forces a fifth colour is open.

\emph{Verification.} Proposition~\ref{prop:upper} and Theorem~\ref{thm:lower} are formalised in Lean~4 with Mathlib,
using only the standard axioms. The formal lower bound assumes Kneser's theorem for compact abelian groups as its one
hypothesis and proves its own form of Lemma~\ref{lem:bfs} from it, by way of the spectral measure of the return-time
correlations; it uses conditional measures on the invariant $\sigma$-algebra in place of the ergodic decomposition.
Planted false variants of the formal statements are all rejected. Two programs that share no code check
Proposition~\ref{prop:upper}: one samples random area-$1$ parallelograms with a horizontal or vertical side in exact
rational arithmetic, and the other checks every horizontal-side area-$1$ parallelogram with vertices in a finite grid
of rationals (vertical sides then follow by the symmetry of the colouring).

\emph{Use of AI.} The four-colouring and the proof of Theorem~\ref{thm:lower} were found with OpenAI's Codex (GPT-6.1).
Anthropic's Claude Fable (5.2) simplified the proof of Theorem~\ref{thm:lower}, and Anthropic's Claude (Opus 5.5)
checked both, wrote the Lean formalisation and the verification programs, found the citation for
Lemma~\ref{lem:bfs}, and drafted this note. The author directed the work and is responsible for its content.


\begin{thebibliography}{9}
\bibitem{BFS} M.~Bj\"orklund, A.~Fish and I.~D.~Shkredov, Sets of transfer times with small densities,
\emph{J. \'Ec. polytech. Math.} \textbf{8} (2021), 311--329; arXiv:1912.08999.
\bibitem{EG79} P.~Erd\H{o}s and R.~L.~Graham, Old and new problems and results in combinatorial number theory: van der
Waerden's theorem and related topics, \emph{Enseign. Math.} \textbf{25} (1979), 325--344.
\bibitem{EG80} P.~Erd\H{o}s and R.~L.~Graham, \emph{Old and New Problems and Results in Combinatorial Number Theory},
Monogr. Enseign. Math. \textbf{28}, Universit\'e de Gen\`eve, 1980.
\bibitem{Kn} M.~Kneser, Summenmengen in lokalkompakten abelschen Gruppen, \emph{Math. Z.} \textbf{66} (1956),
88--110.
\bibitem{K} V.~Kova\v{c}, Coloring and density theorems for configurations of a given volume, \emph{Proc. London
Math. Soc.} (2026), doi:10.1112/plms.70143; arXiv:2309.09973.
\bibitem{L} E.~Lindenstrauss, Pointwise theorems for amenable groups, \emph{Invent. Math.} \textbf{146} (2001),
259--295.
\bibitem{OMA} Open Math Agents, pull request 37124, \emph{Erdos189.erdos\_189.variants.parallelogram}, merged
28 November 2026, \url{https://github.com/lefttosolve2/open-math-agents/pull/37124}.
\end{thebibliography}
\end{document}